\documentclass[11pt]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}\ifdefined\XeTeXversion\else\usepackage[utf8]{inputenc}\fi\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,geometry,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\hypersetup{colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},pdftitle={Supersingular primes and finite detectors for cubic and quartic binomial sums}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}\DeclareMathOperator{\Gal}{Gal}\newcommand{\dens}{\operatorname{dens}}\newcommand{\PGL}{\operatorname{PGL}}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\title[Supersingular primes and binomial sums]{Supersingular primes and finite detectors for cubic and quartic binomial sums}
\author{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 25, 2026}
\begin{abstract}
For $a=-1/3$ or $-1/4$ and every nonzero rational base $m$, we classify
when a finite Galois extension detects vanishing modulo $p^2$ of a truncated
binomial sum. The complete lists consist of thirteen and fifteen complex
multiplication parameters, respectively. At every other rational base
the vanishing primes are infinite and have natural density zero.
The main step concerns quadratic imaginary fields of definition.
We construct odd-degree polynomials of horizontal complex multiplication
isogenies at split levels two and three, identify their unpaired factor
at a ramified auxiliary prime and locate their unique real root using
a prime-element theorem. The argument proves infinitude of supersingular
primes for each noncuspidal rational point of the Fricke quotients
of levels two and three, without a reduction hypothesis at the level. At $m=1$ in both signatures all vanishing
primes larger than three are inert in $\Q(\sqrt{-3})$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Events and detection}
For $a\in\Q$ and integers $k\ge1$ put $\binom ak=a(a-1)\cdots(a-k+1)/k!$ and $\binom a0=1$. For $m\in\Q^\times$ and a prime $p$ put
\[
 S_{a,p}(m)=\sum_{k=0}^{p-1}\binom{2k}{k}\binom ak\binom{-1-a}k m^{-k}.
\]
Write $v_p$ for the valuation on $\Q$ with $v_p(p)=1$, $v_p(0)=+\infty$.
A congruence modulo $p^b$ means that the difference has valuation at least $b$.
All prime densities below refer to rational primes. We omit the finitely many primes at which the base is not a unit, those dividing a denominator or at which a specified curve or field has bad reduction or ramification. A \emph{detector} is a finite Galois extension $L/\Q$ and a conjugacy-invariant subset of its Galois group such that, outside a finite set, an unramified prime has Frobenius in that subset
if and only if $S_{a,p}(m)\equiv0\pmod{p^2}$.

For $s\in\{3,4\}$, called the signature, let $\mathcal P_s(m)$ consist of
the primes $p>3$ with $v_p(m)=0$ for which $S_{-1/s,p}(m)\equiv0\pmod{p^2}$.
Write $\dens$ for natural density among primes.
A finite detector is much more restrictive than a formula testing each individual
prime. A nonempty Frobenius condition in a finite Galois extension has positive
density, so an infinite set of density zero cannot have such a detector.

\subsection{Main results}
For a prime $d$, $X_0(d)$ classifies cyclic degree-$d$ isogenies up to isomorphism
away from the cusps. The Fricke involution $w_d$ exchanges a map with its dual.
Write $X_0^+(d)=X_0(d)/\langle w_d\rangle$. A rational point on this quotient
need not have a rational lift. Each endpoint of an isogeny it represents has a
$j$-invariant of degree at most two. Supersingularity here is geometric, tested
after good reduction over a number field of definition. Outside finitely many
rational primes both endpoints give the same test, since they are isogenous,
and conjugation preserves their unordered pair. A curve has complex multiplication
(CM) when its geometric endomorphism ring in characteristic zero is an order
in an imaginary quadratic field.

\begin{introtheorem}[Rational Fricke points]\label{intro:fricke}
Let $P\in X_0^+(d)(\Q)$ be noncuspidal and let $\mathcal S(P)$ be the set of
rational primes of supersingular reduction of its endpoints. Then
\[
 d\in\{2,3\}\quad\Longrightarrow\quad
 \#\mathcal S(P)=\infty,\qquad
 \dens\mathcal S(P)=
 \begin{cases}1/2&\text{in the CM case},\\0&\text{otherwise}.\end{cases}
\]
\end{introtheorem}
See Theorem~\ref{th:all-rational-imaginary-edges} for the proof.
Elkies treated elliptic curves over number fields with a real embedding
\cite{elk}, as well as a norm criterion \cite[p.~566]{el87}.
Jao \cite[Theorem~1.1]{jao} treated $d=3,5,7,11,13,19$ under an
additional condition excluding supersingular reduction at the level.
The argument below avoids this local hypothesis for $d=3$
and also applies at the even level $d=2$. That article leaves out
the prime two and refers to Jao's thesis \cite{jaoth} for a discussion of
that case.
The horizontal CM isogenies form an odd orbit, while the involution of
inertia pairs all but one of its members. 

\begin{introtheorem}[Finite detection]\label{intro:detect}
Let $\mathcal L_3,\mathcal L_4$ be the two explicit sets listed in
Theorem~\ref{th:list}, in that order. Write $\mathbf 1_U$ for the indicator of a set $U$.
For $m\in\Q^\times$ and $s=3,4$ we have
\[
 \begin{aligned}
 &|\mathcal L_3|=13,\qquad |\mathcal L_4|=15,\\
 &\mathcal P_s(m)\text{ has a finite detector}\iff m\in\mathcal L_s,\\
 &\#\mathcal P_s(m)=\infty,\qquad
 \dens\mathcal P_s(m)=\tfrac12\,\mathbf 1_{\mathcal L_s}(m)\quad(s=3,4).
 \end{aligned}
\]
For $m\in\mathcal L_s$ the detector is inertness in the CM field
of the associated curve defined in Section~\ref{sec:ell}.
\end{introtheorem}
The proof follows Theorem~\ref{th:all-rational-imaginary-edges}. This classifies
the divisibility event alone. It makes no assertion about a weighted companion sum.

\begin{introcorollary}[Unit base]\label{intro:unit}
For both signatures,
\[
 \mathcal P_s(1)\subseteq\{p:p\equiv2\pmod3\},\qquad
 \#\mathcal P_s(1)=\infty,\qquad\dens\mathcal P_s(1)=0.
\]
\end{introcorollary}
The splitting restriction is proved in Corollary~\ref{cor:unit-inert}.
It does not suffice for vanishing, as the density statement also shows.

\section*{Proof strategy and dependencies}

The polynomial identity of Sun \cite{su3,su4} equates the local event to a
Hasse-invariant test. The projective Galois action controls both residue degrees.
The CM list comes from an independent calculation with traces and norms.
Section~\ref{sec:imag-new} explains the exact coverage of several earlier
tests, including their limitations at the unit base. The proof of infinitude
in Section~\ref{sec:split-cm-edges} works independently of these tests.

Figure~\ref{fig:dependencies} shows which results each proof uses.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 stepbox/.style={draw,rounded corners=1pt,align=center,text width=4.3cm,
 minimum height=1.05cm,inner sep=3pt,font=\small},
 ext/.style={stepbox,draw=citeblue,dashed}, main/.style={stepbox,thick,fill=black!5},
 go/.style={->,shorten >=1pt,shorten <=1pt}]
\node[ext] (cm) at (0,0) {CM, Maier and Deuring\\\cite{cox,maier,lang}};
\node[ext] (pnt) at (5,0) {Mitsui and Kai\\\cite{mitsui,kai}};
\node[ext] (open) at (10,0) {Serre and Elkies\\\cite{ser,elk}};
\node[stepbox] (edge) at (0,-1.7) {Ramified sign\\Lemma~\ref{lem:horizontal-edge-polynomial}};
\node[stepbox] (root) at (5,-1.7) {Real root\\Lemma~\ref{lem:placing-edge-root}};
\node[stepbox] (gal) at (10,-1.7) {Density argument\\Proof of Theorem~\ref{th:sheets}};
\node[main] (a) at (5,-3.5) {Theorem~\ref{intro:fricke}\\Theorem~\ref{th:all-rational-imaginary-edges}};
\node[ext] (sun) at (0,-3.5) {Sun and Hasse test\\\cite{su3,su4,sil}};
\node[ext] (tab) at (10,-3.5) {CM discriminants\\\cite{kum}};
\node[stepbox] (loc) at (0,-5.2) {Local comparison\\Lemmas~\ref{lem:hasse} and \ref{lem:qcurve}};
\node[stepbox] (lists) at (10,-5.2) {CM parameters\\Theorem~\ref{th:list}};
\node[main] (b) at (5,-5.2) {Theorem~\ref{intro:detect}\\Detector classification};
\node[main] (c) at (5,-6.9) {Corollary~\ref{intro:unit}\\Corollary~\ref{cor:unit-inert}};
\draw[go] (cm)--(edge); \draw[go] (pnt)--(root);
\draw[go] (edge)--(root); \draw[go] (open)--(gal);
\draw[go] (root)--(a); \draw[go] (gal.south west)--([yshift=2mm]a.east);
\draw[go] ([xshift=-1.2mm]open.south west)--(a.north east);
\draw[go] (edge.south)--(a.north west);
\draw[go] (sun)--(loc); \draw[go] (tab)--(lists);
\draw[go] (loc)--(b); \draw[go] (lists)--(b); \draw[go] (a)--(b); \draw[go] (b)--(c);
\draw[go] (loc.south) |- (c.west);
\end{tikzpicture}

\caption{Dependencies among the main results. Dashed boxes give external
inputs. Thin borders mark intermediate steps and heavy borders mark the
main conclusions. The density argument applies to a pair of conjugate
isogenous curves. Lemma~\ref{lem:qcurve} supplies the isogenies for the
two binomial families, and the hypothesis supplies them in
Theorem~\ref{intro:fricke}. Elkies' theorem covers the points whose
endpoints have a real field of definition. Uses that already follow from
a chain of arrows are not always drawn separately.}\label{fig:dependencies}
\end{figure}

\section{Quadratic sheets of the cubic and quartic families}\label{sec:ell}
Fix $s=3$ or $4$, $a=-1/s$, and $m\in\Q^\times$. The substitution $a\mapsto-1-a$ leaves $S_{a,p}$ fixed.
Write $\F_q$ for a finite field of $q$ elements, $q$ a prime power. Let $t^2=1-4/m$, $k=\Q(t)$, and let $E_t:y^2=x^3+A_s(t)x+B_s(t)$, where
\[
\begin{array}{c|cc|c}
s&A_s(t)&B_s(t)&C_s\\\hline
3&3(4t-5)&2(2t^2-14t+11)&27\\
4&-3(3t+5)/2&-9t-7&64.
\end{array}
\]
The formula $\Delta=-16(4A_s^3+27B_s^2)$ gives respectively
\[
 \Delta_3=-6912(t-1)(t+1)^3,\qquad
 \Delta_4=5832(t-1)^2(t+1).
\]
We denote the corresponding invariants by $j_s(t)$.
At $p>3$ such that $v_p(m)=0$, $t$ is integral and
$(1-t)(1+t)=4/m$ is a unit. Thus both factors are units
and the displayed models have good reduction there. Here and below $p$ excludes $2,3$ and the finite set of bad primes for the stated data, including those ramified in $k$. Supersingularity refers to the geometric reduction, which can be tested after any finite residue-field extension.
\begin{lemma}\label{lem:hasse}For either signature and every such rational prime $p$, $S_{a,p}(m)$ vanishes modulo $p^2$ if and only if $E_t$ is supersingular at a prime of $k$ above $p$. Either conjugate choice of $t$ gives the same answer.\end{lemma}
\begin{proof}
Write $(u)_j=u(u+1)\cdots(u+j-1)$ with $(u)_0=1$.
Set $a_0=1/s$, $\lambda=a_0(1-a_0)$, $c_j=(a_0)_j(1-a_0)_j/(j!)^2$
and $b_j=C_s^jc_j$. Factoring the multiples of $s$ in $(sj)!$, or comparing
the ratios $b_{j+1}/b_j=C_s(j+a_0)(j+1-a_0)/(j+1)^2$ and the initial
value $1$, gives
\[
 b_j=\begin{cases}
 \binom{2j}j\binom{3j}j,&s=3,\\
 \binom{2j}j\binom{4j}{2j},&s=4.
 \end{cases}
\]

\emph{The square identity and truncation.}
We give details of the two polynomial congruences of Sun
\cite[Theorem~2.1]{su3}, \cite[Theorem~4.1]{su4}, including the extension
to nonsplit arguments. Work first with power series over $\Q$. Write
$Y(X)=\sum_{j\ge0}c_jX^j$, $z=X(1-X)$, and $Y(X)=F(z)$, using the
inverse with constant term zero. The coefficient ratio gives
\[
 X(1-X)Y''+(1-2X)Y'-\lambda Y=0.
\]
Since $z'=1-2X$, $z''=-2$ and $(z')^2=1-4z$, this becomes
\[
 z(1-4z)F''+(1-6z)F'-\lambda F=0.
\]
Put $P=(1-6z)/(z(1-4z))$, $Q=-\lambda/(z(1-4z))$, and $W=F^2$.
Then $W'=2FF'$, $W''=2(F')^2-PW'-2QW$ and differentiation with
$F''=-PF'-QF$ gives
\[
 W^{(3)}+3PW''+(P'+2P^2+4Q)W'+(2Q'+4PQ)W=0.
\]
Multiplication by $z^3(1-4z)$ yields the coefficients $z^3(1-4z)$,
$3z^2(1-6z)$, $z(1-(12+4\lambda)z)$ and $-2\lambda z$, respectively.
Thus for $\theta=z\,d/dz$,
\[
 \theta^3 W=2z(2\theta+1)(\theta^2+\theta+\lambda)W.
\]
Writing $W=\sum_{j\ge0}w_jz^j$ gives $w_0=1$ and
\[
 (j+1)^3w_{j+1}=2(2j+1)(j+a_0)(j+1-a_0)w_j,
 \qquad w_j=\binom{2j}j c_j.
\]

Let $n=\lfloor p/s\rfloor$. As $p\equiv\pm1\pmod s$, the two initial
Pochhammer parameters reduce to $-n,n+1$ in some order. For $0\le j<p$,
\[
 v_p(c_j)\ \ge\ \mathbf1_{j>n}+\mathbf1_{j>p-1-n}.
\]
Truncating $Y(X)^2=\sum_j w_j X^j(1-X)^j$ to indices below $p$ on
each side preserves coefficients of degree below $p$. In a higher degree,
a term $c_i c_j$ on the left has $i+j\ge p$. If one index is at most
$n$, the other exceeds $p-1-n$. Otherwise both exceed $n$. In either
case the product is in $p^2\Z_{(p)}$, where $\Z_{(p)}$ denotes the rationals
integral at $p$. On the right $2j\ge p$ forces $j>n$ and
$p\mid\binom{2j}j$. Consequently the truncated polynomial identity holds
modulo $p^2$. Substitution of $X=(1-t)/2$ gives $z=1/m$ and
\[
 S_{-1/s,p}(m)\equiv
 \left(\sum_{j=0}^{p-1}c_j\left(\frac{1-t}{2}\right)^j\right)^2
 \pmod{p^2}.
\]
This substitution is integral in the local ring at the chosen prime.
Its maximal ideal is generated by $p$ since the extension is unramified.
Thus the square vanishes modulo $p^2$ precisely when the inner sum vanishes
modulo $p$. Reduction of $c_j$ gives the Legendre polynomial
\[
 P_n(t)=\sum_{j=0}^n\frac{(-n)_j(n+1)_j}{(j!)^2}
                \left(\frac{1-t}{2}\right)^j .
\]

\emph{The coefficient of the Hasse invariant.}
Put $h=(p-1)/2$ and write $H_s(t)=[x^{2h}](x^3+A_s(t)x+B_s(t))^h$.
We reproduce the local comparison of \cite{su3,su4} by coefficient
extraction over the entire residue field. Translating $x$ does not affect
this coefficient modulo $p$. Indeed $\binom{i}{p-1}$ is divisible by $p$
for $p\le i\le 3h<2p-1$, by the product of $p-1$ consecutive factors
in its numerator. In signature three take $x=X+3$. The cubic becomes
$X^3+(3X+2(1+t))^2$, whence
\[
 \begin{aligned}
 H_3(t)&=\sum_{j=0}^{\lfloor p/3\rfloor}
 \binom hj\binom{p-1-2j}j 3^{p-1-3j}\bigl(2(1+t)\bigr)^j\\
 &\equiv\sum_{j=0}^{\lfloor p/3\rfloor}
 \binom{2j}j\binom{3j}j\left(\frac{1+t}{54}\right)^j
 = P_n(-t)\quad\text{in characteristic }p .
 \end{aligned}
\]
Here $\binom hj\equiv(-1)^j\binom{2j}j/4^j$ and
$\binom{p-1-2j}j\equiv(-1)^j\binom{3j}j$ by multiplying their factors.
The polynomial $P_n(-t)=(-1)^nP_n(t)$ has the same zeros.
In signature four take $x=X-2$. The cubic is
$X(X^2-6X+9(1-t)/2)$. To get $X^h$ from the parenthesized factor
raised to $h$, the numbers of quadratic and constant terms must agree.
Hence
\[
 \begin{aligned}
 H_4(t)&=(-6)^h\sum_{j=0}^{\lfloor p/4\rfloor}
  \binom h{2j}\binom{2j}j\left(\frac{1-t}{8}\right)^j\\
 &\equiv(-6)^h\sum_{j=0}^{\lfloor p/4\rfloor}
 \binom{4j}{2j}\binom{2j}j\left(\frac{1-t}{128}\right)^j
 =(-6)^h P_n(t)\quad\text{in characteristic }p,
 \end{aligned}
\]
since $\binom h{2j}\equiv\binom{4j}{2j}/16^j$.
The nonzero factors preserve the zero set. The Hasse-invariant criterion
\cite[Chapter~V, Theorem~4.1]{sil} identifies this zero set with
supersingular reduction. As $P_n(-t)=(-1)^nP_n(t)$, both choices give
the same test.
\end{proof}
\begin{lemma}\label{lem:qcurve}The curves $E_t$ and $E_{-t}$ are geometrically isogenous of degree $3$ for $s=3$ and degree $2$ for $s=4$.\end{lemma}
\begin{proof}For $s=3$ the point $P=(3,2(t+1))$ lies on the curve. Its tangent slope is $(27+A_3(t))/(4(t+1))=3$, so $x(2P)=3$ and $2P=-P$. With $A=A_3(t)$ and $B=B_3(t)$, V\'elu's formulas \cite{velu} on $\{O,P,-P\}$ give
\[
 A'=A-10(27+A)=9A_3(-t),\qquad
 B'=B-14(135+9A+2B)=-27B_3(-t).
\]
Indeed $A'=-9(12t-15)-270=-108t-135$ and
$B'=-27(4t^2-28t+22)-126(12t-15)-1890
=-108t^2-756t-594$.
For a model $y^2=x^3+ax^2+bx+c$ the twist by a nonzero scalar
$D$ replaces $(a,b,c)$ by $(Da,D^2b,D^3c)$, as one sees by
$(x,y)\mapsto(Dx,D\sqrt D\,y)$. This quotient is therefore
the quadratic twist by $-3$ of $E_{-t}$. For $s=4$ translating the two-torsion point $(-2,0)$ to zero gives $y^2=x^3-6x^2+\frac92(1-t)x$. The degree-two map with kernel generated by $(0,0)$ sends $y^2=x^3+ax^2+bx$ to $Y^2=X^3-2aX^2+(a^2-4b)X$. In fact the coordinates $X=x+a+b/x$, $Y=y(1-b/x^2)$ satisfy
\[
 Y^2=(x+a+b/x)(x-b/x)^2=X((X-a)^2-4b),
\]
and each general $X$ determines the two roots of $x^2+(a-X)x+b=0$,
with $y$ recovered from $Y$. The two poles of $X$ occur at the
origin of the group and at $(0,0)$, which therefore form the kernel.
Here $-2a=12$ and $a^2-4b=36-18(1-t)=18(1+t)$.
These equal $(-2)(-6)$ and $(-2)^2\tfrac92(1+t)$,
respectively, so the quotient is the twist by $-2$ of the
translated model at $-t$.\end{proof}
\begin{theorem}\label{th:sheets}For every $m\in\Q^\times$ in either signature, a CM fibre has a detector, namely inertness in its imaginary quadratic CM field. For a non-CM fibre the set of primes in Lemma~\ref{lem:hasse} has natural density zero among \emph{rational} primes, including the primes inert in the quadratic field of definition. Thus a detector exists for a non-CM parameter if and only if the curve has only finitely many supersingular primes. If $1-4/m\ge0$, no non-CM fibre admits a detector. In signature three this last exclusion also holds whenever Jao's ordinary-reduction hypothesis at $3$ holds on the corresponding rational point of $X_0(3)/w_3$. In signature four it also holds on a nonreal sheet whenever $v_r(m)$ is odd at some rational prime $r\equiv1\pmod4$. In particular the parameter $m=5/2$ gives an infinite set of density zero.\end{theorem}
\begin{proof}Deuring's reduction criterion~\cite[Chapter~13, Theorem~12]{lang} gives the CM assertion over the algebraic closure, hence for every residue degree. Suppose the elliptic curve is non-CM, so $\operatorname{End}^0_{\overline\Q}(E_t)=\Q$. Here a superscript $0$ on an endomorphism or homomorphism group denotes tensoring with $\Q$.
Fix an auxiliary rational prime $\ell>3$. For $\sigma\in G_{\Q}=\Gal(\overline\Q/\Q)$ choose an isogeny $u_\sigma:{}^\sigma E_t\to E_t$, using the identity on $G_k$, and a fixed geometric isogeny of Lemma~\ref{lem:qcurve} otherwise. Put $E=E_t$ and write $T_\ell E=\varprojlim_n E[\ell^n]$ for the Tate module,
where $E[N]$ denotes the subgroup killed by $N$ and the transition maps are multiplication by $\ell$.
On $V_\ell E=T_\ell E\otimes_{\Z_\ell}\Q_\ell$ the projective class of $u_\sigma\circ\sigma$ defines a continuous representation $\rho:G_\Q\to\PGL_2(\Q_\ell)$. Indeed two isogenies between these curves are rational multiples in $\operatorname{Hom}^0$. Applying this to $u_\sigma{}^\sigma u_\tau$ and $u_{\sigma\tau}$ proves multiplicativity after projectivization. Continuity follows by fixing a finite field of definition of the isogeny and using continuity of the Tate-module action on each coset. The image is compact and open in $\PGL_2(\Q_\ell)$ because its restriction to $G_k$ is the projectivization of an open subgroup of $\operatorname{GL}_2(\Z_\ell)$ by Serre's open image theorem~\cite{ser}.

This construction only uses that the two conjugate models are isogenous
and have non-CM endomorphism algebra. The same proof works for any non-CM
curve over a quadratic field isogenous over $\overline\Q$ to its conjugate,
and over $\Q$ using only the identity. Indeed if $\phi$ is one such
isogeny, the dual composed with any other homomorphism is a scalar
in $\operatorname{End}^0(E_t)=\Q$. Projectivization removes precisely
the nonzero scalar ambiguity.

For good unramified $p\ne\ell$, let $g$ be an arithmetic Frobenius and $f\in\{1,2\}$ its residue degree in $k$. The projective class of $g^f$ is that of Frobenius on $E$ over $\F_{p^f}$. On a supersingular fibre $p$ divides the integral trace $a_p$
of this Frobenius \cite[Chapter~V]{sil}. If $f=1$, Hasse's bound
$|a_p|\le2\sqrt p<p$ gives $a_p=0$. If $f=2$, then
$a_p/p\in\{-2,-1,0,1,2\}$. In both cases, for the characteristic
roots $\alpha,\beta$ we have
\[
 \frac{\alpha}{\beta}+\frac{\beta}{\alpha}
 =\frac{a_p^2}{p^f}-2 \in\{-2,-1,2\}.
\]
Thus their ratio has order $2,3$ or $1$. A repeated root is a rational
scalar $\pm p$ in the degree-two residue case. Cayley--Hamilton then
shows that the square of the difference between the Frobenius endomorphism
and that scalar vanishes. A nonzero endomorphism is an isogeny and its
square cannot vanish. The projective $6$th power of $g^f$ is therefore
trivial even in the repeated-root case, so $\rho(g)^{12}=1$.
In the compact open image the set satisfying $z^{12}=1$ has Haar measure zero. In matrix coordinates it is a proper algebraic condition: the off-diagonal entries of the 12th power vanish and its diagonal entries agree. At least one of these polynomials is nonzero on every open chart, since a nonempty $\ell$-adic open set is Zariski dense. For the measure assertion, in one variable a nonzero polynomial has finitely many
zeros. In more variables expand in the last variable. The points where all
coefficient polynomials vanish lie in the zero set of one nonzero coefficient,
a null set by induction. Elsewhere each fibre is finite, so Fubini gives
measure zero in local coordinates. Haar measure in these coordinates
has a nonvanishing analytic density with respect to additive measure. Take decreasing open normal subgroups $U_r$ in the compact image
with trivial intersection. The sets $\{z:z^{12}\in U_r\}$ are
conjugacy-stable and decrease to this null set. Chebotarev applied to
each finite quotient shows that its Haar proportion bounds the upper
prime density from above. Continuity of measure gives upper density zero. Lemma~\ref{lem:hasse} now proves the claimed density.

A nonempty union of conjugacy classes in a finite Galois group has positive prime density. Its empty union detects precisely sets that are finite up to the allowed finite errors. For a real sheet $k$ embeds in $\mathbb R$; Elkies proves infinitude of supersingular prime ideals over every such number field [\ref{bib:Elkies}]. Infinitely many lie above distinct rational primes. Over an imaginary quadratic sheet in signature three, the order-three subgroup in Lemma~\ref{lem:qcurve} and its dual are interchanged by conjugation. For a non-CM pair this follows also from the one-dimensional rational Hom space: the conjugate return isogeny of degree three has the same kernel as its dual, since equal degrees force the rational multiple to be $\pm1$ after identifying the twists. Thus the unordered isogeny pair gives a rational point of $X_0(3)/w_3$. Jao [\ref{bib:Jao}, Theorem~1.1] gives infinitely many supersingular primes whenever the curve has good ordinary reduction at $3$ (on the field on which that hypothesis is imposed). For signature four the explicit trace and norm in the next section give
\[
 N_{k/\Q}(j_4(t)-1728)=4096m(8m-81)^2
\]
when the sheet is quadratic. If a prime $r\equiv1\pmod4$ has odd valuation in $m$, its valuation in the absolute norm is odd as well. The norm is nonzero on the imaginary sheets $0<m<4$. In particular $j_4(t)$ cannot be rational in this case since a rational number has a square norm in a quadratic field. Elkies' norm criterion [\ref{bib:Elkies1987}, p.~566; see also \ref{bib:Jao}, Section~5] proves infinitude over $k$. For $m=5/2$ take $r=5$.
A degree-two singular modulus has two real conjugates, since the principal
form gives a real conjugate and the minimal polynomial is quadratic.
Here the invariant is nonrational and belongs to an imaginary quadratic
field. Thus it cannot be CM.\end{proof}
\section{Explicit CM lists}
We first enumerate the CM fibres independently of the infinitude argument. Only the enumeration is used in the next two sections. The assertion about detectors then follows from the proof of Theorem~\ref{intro:detect} at the end of Section~\ref{sec:split-cm-edges}.
\begin{theorem}\label{th:list}The complete rational CM parameter sets for signatures $3$ and $4$ respectively are
\begin{align*}
 &-1000000,\,-12096,\,-4096,\,-320,\,-64,\,-64/9,\,-1,\,8/27,\,64/27,\,4,\,8,\,54,\,125;\\
 &-3111696,\,-103680,\,-1296,\,-192,\,-3969/64,\,-16,\,-9/4,\,81/64,\\
 &\hspace{40mm}4,\,81/8,\,36,\,324,\,9604,\,39204,\,384238404.
\end{align*}
\end{theorem}
\begin{proof}The formula $j=1728\cdot4A^3/(4A^3+27B^2)$ gives
\[
 j_3(t)=\frac{432(4t-5)^3}{(t-1)(t+1)^3},\qquad j_4(t)=\frac{64(3t+5)^3}{(t-1)^2(t+1)}.
\]
Let $T_s=j_s(t)+j_s(-t)$ and $N_s=j_s(t)j_s(-t)$. Substituting $t^2=1-4/m$ and clearing the indicated denominators gives
\[
\begin{array}{c|cc}
 s&T_s(m)&N_s(m)\\\hline
3&27m(729m^2-3402m+2944)&729m(9m+64)^3\\
4&64(64m^2-207m+54)&4096(4m+9)^3 .
\end{array}
\]
A singular modulus, meaning the invariant of a CM elliptic curve, in $\Q(t)$ has class number one or two. There are thirteen and twenty-nine order discriminants respectively, including nonfundamental orders [\ref{bib:table}, Sections~8.1--8.2 and Table~1]. For a rational singular modulus $j$, take all nonzero rational roots of $j^2-T_s(m)j+N_s(m)$. For a quadratic singular modulus with minimal polynomial $X^2-uX+v$, take the common rational roots of $T_s(m)-u$ and $N_s(m)-v$. These tests are necessary and sufficient: they mean that $j_s(t)$ or its conjugate is that singular modulus, and the two fibres are isogenous. Here are the intermediate calculations. Write $-D$ for the order discriminant.
For class number one put $P_s=j^2-jT_s+N_s$.
Each $L_s$ in the table is the product of all the integral primitive
linear factors of $P_s$, with multiplicity, including any factor $m$.
In the adjoining column $r_s$ is a prime for checking that there is
no further rational root. A dash means that the quotient is constant.
\[
\begin{array}{r|rr|rr}
 D& L_3&r_3&L_4&r_4\\ \hline
 3&m(9m+64)^3&-& (4m+9)^3&-\\
 4&1&5&m(8m-81)^2&-\\
 7&1&2&(64m-81)^2(64m+3969)&-\\
 8&(27m-8)^2&11&m-4&3\\
 11&(27m-64)^2&5&1&3\\
 12&m-4&7&4m+9&7\\
 16&1&5&8m-81&5\\
 19&1&5&1&5\\
 27&9m+64&7&1&7\\
 28&1&2&64m+3969&11\\
 43&1&11&1&11\\
 67&1&17&1&17\\
 163&1&19&1&41
\end{array}
\]
More precisely, divide $P_s$ by $L_s$ and divide the result by the
gcd of its integer coefficients to obtain $Q_s$. In every nonconstant
case the leading coefficient is nonzero modulo $r_s$ and
$\gcd(Q_s,m^{r_s}-m)=1$ in $\F_{r_s}[m]$. The denominator of any
rational root in lowest terms would divide the leading coefficient,
so that reduction would give a root in $\F_{r_s}$, a contradiction.
For instance at $D=8$, $j=8000$ gives
\[
 P_3=(27m-8)^2(729m^2-200016m+1000000).
\]
The quadratic becomes $3m^2+8m+1$ modulo $11$, of discriminant
$8$ modulo $11$, a nonsquare.

For class number two take the primitive gcd of $T_s-u$ and $N_s-v$
with positive leading coefficient. One computes it by replacing each
successive pair $(U,V)$ by $(V, U\bmod V)$ over $\Q[m]$ until the
second entry vanishes, then clearing denominators and content.
The linear outputs are recorded as $(D,\text{root})$:
\[
\begin{aligned}
s=3:\quad &(15,-1),(24,8),(48,54),(51,-64),(60,125),\\
          &(75,-320),(123,-4096),(147,-12096),(267,-1000000),\\
s=4:\quad &(20,-16),(24,36),(36,-192),(40,324),(52,-1296),\\
          &(72,9604),(88,39204),(100,-103680),(148,-3111696),\\
          &(232,384238404).
\end{aligned}
\]
The only outputs of higher degree are
\[
\begin{array}{cr|l}
s&D&\text{primitive gcd}\\ \hline
3&20&729m^2+864m+8000\\
3&32&729m^2+7884m+125000\\
3&35&729m^2-15552m+262144\\
4&15&4096m^2-13248m+194481 .
\end{array}
\]
Their discriminants are negative. All remaining gcds are $1$.
For example at $D=15$ the class polynomial is
$X^2+191025X-121287375$. Substitution gives
$T_4+191025=4096m^2-13248m+194481$ and this divides
$N_4+121287375$ with quotient $64m+639$.
Combining the two calculations, discarding $m=0$ and counting repeated
bases only once gives the lists. In particular different order
discriminants may give the same base when the two rational invariants
come from distinct orders.

For an independent check, \texttt{cm\_values.py} reconstructs the class polynomials from the complex formula, and \texttt{verify\_cm\_tables.py} verifies the twenty-six divisions and the fifty-eight gcds above. For each discriminant $-D$ it enumerates primitive reduced forms $[a,b,c]$ with $4ac-b^2=D$, $|b|\le a\le c$, and $b\ge0$ at either boundary. At $\tau=(-b+i\sqrt D)/(2a)$ one has $|z|=|e^{2\pi i\tau}|\le e^{-\pi\sqrt3}<1/200$. With $\sigma_j(n)=\sum_{d\mid n}d^j$, compute $E_4=1+240\sum\sigma_3(n)z^n$ and $E_6=1-504\sum\sigma_5(n)z^n$. Beyond $n=128$, the absolute error in either is at most $510\cdot129^6/200^{129}$: $\sigma_j(n)\le n^{j+1}$ and consecutive majorants have ratio below $1/100$. Evaluate $j=1728E_4^3/(E_4^3-E_6^2)$ by complex interval arithmetic. The known integrality of the class-polynomial coefficients allows rounding only if each interval lies wholly within distance $1/2$ of one integer. Exact rational polynomial gcd and factorization give the displayed lists.\end{proof}
\section{Two-isogenous curves on imaginary quadratic sheets}\label{sec:imag-new}
Throughout this section $m\in\Q$, $0<m<4$, $t^2=1-4/m$, and $k=\Q(t)$.
Write $N=N_{k/\Q}$ and $v_q(q)=1$. A prime $q$ is a witness for a positive rational number $b$ if $q\equiv1\pmod4$ and $v_q(b)$ is odd.

The CM exceptions on these sheets admit a short independent check.
The minimal polynomial of a singular modulus has a real root, given by the principal reduced form (at real part $0$ or $-1/2$). If its degree is two, its other root is real as well because its coefficients are real. Thus a singular modulus in the imaginary quadratic field $k$ is rational. Conversely, if the two marked invariants agree, the geometric isogeny in Lemma~\ref{lem:qcurve} gives a self-isogeny of degree $3$ or $2$. A non-CM elliptic curve has only endomorphisms of square degree. On substituting the displayed $T_s,N_s$ of the preceding section one gets
\[
 T_3^2-4N_3=729m(m-4)(27m-64)^2(27m-8)^2,\qquad
 T_4^2-4N_4=4096m(m-4)(64m-81)^2 .
\]
Consequently the cubic CM bases in this interval are exactly $8/27,64/27$, and the quartic one is $81/64$. Below, all conclusions about absence of a detector are for non-CM bases.

\begin{lemma}\label{lem:two-norm}
Let $E$ be given over $k$ by $y^2=f(x)$ with $f$ monic, separable, cubic, and let $e\in k$ be a root. If $N(f'(e))$ has a witness, a non-CM $E$ has infinitely many supersingular primes.
\end{lemma}
\begin{proof}
Translate $x=e+X$. The resulting cubic is $X^3+dX^2+bX$ with $b=f'(e)$. Quotienting by the point $(0,0)$ gives $E':Y^2=X^3-2dX^2+(d^2-4b)X$. An equation $Y^2=X^3+DX^2+BX$ has discriminant $16B^2(D^2-4B)$, so
\[
 \Delta(E')=256b(d^2-4b)^2 .
\]
For this last equation put $c_4=16(D^2-3B)$ and
$c_6=-64D^3+288DB$. Expanding gives
$c_4^3-c_6^2=1728\cdot16B^2(D^2-4B)$.
With $D=-2d$, $B=d^2-4b$ this proves
$j(E')-1728=c_6(E')^2/\Delta(E')$ from $j=c_4^3/\Delta$. Since $E'$ is non-CM, $c_6(E')\ne0$. In $k^\times/k^{\times2}$ the class of $j(E')-1728$ equals the class of $b$. Thus a witness for $N(b)$ is also one for $N(j(E')-1728)$. In particular $j(E')\notin\Q$, since otherwise its norm after subtraction of $1728$ would be a rational square. Elkies' norm criterion [\ref{bib:Elkies1987}, p.~566; \ref{bib:Jao}, Section~5.1] gives infinitely many supersingular primes for $E'$. Outside finitely many primes the isogeny reduces to an isogeny, which preserves supersingularity. Each rational prime has at most two primes of $k$ above it, so infinitely many distinct rational primes occur.
\end{proof}

\begin{theorem}\label{th:neighbor-tests}
Each of the following conditions guarantees infinitely many supersingular primes and hence, for non-CM parameters, absence of a finite detector.
\begin{enumerate}
\item In signature four, suppose $u\in\Q$, $u^2>2$, $m=4/(u^2-1)^2$, and $u^2-1$ has a witness.
\item In signature three, suppose $h\in\Q$, $(h+2)^2>12$,
\[
 m=\frac{432}{(h-1)^2(h+2)^2(h+5)^2},
\]
with nonzero denominator, and $(h-1)(h+5)$ has a witness.
\end{enumerate}
For each signature these two-torsion computations, together with the direct test of Theorem~\ref{th:sheets}, exhaust the witnesses furnished by an isogeny whose kernel is an order-two subgroup defined over $k$.
\end{theorem}
\begin{proof}
On the quartic sheet use the translated model from Lemma~\ref{lem:qcurve}. Its roots are $0$ and $3\pm3z/2$, where $z^2=2(1+t)$. The root $0$ gives
$N(f'(0))=(9/2)^2(1-t^2)=81/m$, with precisely the witnesses of $m$.
For the other roots to belong to $k$, write $z=u+vt$, $u,v\in\Q$. Then
$uv=1$ and $u^2+v^2 t^2=2$. This yields $t^2=2u^2-u^4$, $m=4/(u^2-1)^2$, and $u^2>2$ by $t^2<0$. Conversely $z=u+t/u$ then supplies the desired square root. At $e=3+3z/2$ one has
\[
 f'(e)=e(3z)=\tfrac92z(2+z),\quad
 Nz=2(u^2-1),\qquad N(2+z)=2(u+1)^2 .
\]
Thus $N(f'(e))=81(u^2-1)(u+1)^2$. Taking $-z$ instead of $z$ amounts to taking $-u$ and yields the same square class. Apply Lemma~\ref{lem:two-norm}.

On the cubic sheet put $f(x)=x^3+(12t-15)x+4t^2-28t+22$. For a root $e$ one has
\[
 (2t+3e-7)^2=(3-e)^3 .
\]
The value $e=3$ would force $t=-1$. For $e\in k$ set $z=(2t+3e-7)/(3-e)$. Then
\[
 e=3-z^2,\qquad 2t=z^3+3z^2-2,\qquad f'(e)=3z^3(z+2).
\]
Conversely these equations produce a root for any such $z$. Necessarily $z\notin\Q$. Set $h=z+\bar z$ and $b=z\bar z$. Adding the equations for $2t$ and $-2t$ gives
\[
 3(h+2)b=h^3+3h^2-4=(h-1)(h+2)^2 .
\]
If $h=-2$, then $N(z+2)=b+2h+4=b$. Thus $N(f'(e))=9b^4$, a square.
If $h\ne-2$, write $b=(h-1)(h+2)/3$ and $D=h^2-4b=(8-4h-h^2)/3<0$.
Using $z^2=hz-b$ in the expression for $2t$ gives
\[
 t=\frac{h^2+4h+1}{6}(2z-h),\qquad
 t^2=\frac{(h^2+4h+1)^2(8-4h-h^2)}{108}.
\]
Clearing denominators in $1-t^2$ gives $(h-1)^2(h+2)^2(h+5)^2/108$. Conversely, starting with the rational $h$ and $m$ in (2), the roots $z=(h\pm\sqrt D)/2$ give the two choices of $t$. The factor $h^2+4h+1$ cannot vanish for rational $h$, so $\Q(z)=\Q(t)$. Finally
\[
 N(f'(e))=9b^3(b+2h+4),\qquad
 b+2h+4=(h+2)(h+5)/3 .
\]
Its square class is $(h-1)(h+5)$. Lemma~\ref{lem:two-norm} now applies. All roots giving a $k$-rational order-two subgroup were included. For CM bases infinitude follows separately from Deuring.
\end{proof}

\begin{corollary}\label{cor:new-progs}
There are infinitely many quartic bases certified by the two-isogeny test even when $m$ is a rational square, and infinitely many cubic bases certified even with supersingular potential good reduction at $3$.
\end{corollary}
\begin{proof}
For the quartic family take $u=25n+4$, $n\ge0$. Then $u^2-1\equiv15\pmod{25}$, so $5$ is a witness, whereas every valuation of $m$ is even. The bases decrease strictly from $4/225$, below the quartic CM value.
For the cubic family take $h=75n+5$, $n\ge0$. Then $(h-1)(h+5)\equiv 15\pmod{25}$. The three denominator factors of $m$ are units at $3$, so $v_3(m)=3$. The bases decrease strictly from $27/4900$, below both cubic CM values. The next calculation proves the stated reduction type.
\end{proof}

\begin{lemma}\label{lem:jao-den}
In signature three the geometric reduction at a place above $3$ is potentially supersingular if $v_3(m)>-3$, potentially good ordinary if $v_3(m)=-3$, and potentially multiplicative if $v_3(m)<-3$. In particular the non-supersingular condition in Jao's Theorem~1.1 holds if $27$ divides the reduced denominator of $m$.
\end{lemma}
\begin{proof}
Write $e=v_3(m)$. The two invariants are the roots of $X^2-T_3X+N_3$. For $e\ge-2$, the explicit $T_3,N_3$ have positive valuation, as $729m^2$, $3402m$, and $9m$ are integral and $v_3(27m),v_3(729m)>0$. Both roots therefore have positive valuation. For $e=-3$, set $m=w/27$, with $w$ a $3$-adic unit. Then $T_3=w(w^2-126w+2944)$ is a unit since $w^2+1\equiv2\pmod3$, and $N_3=w(w+192)^3$ is a unit. Both roots are integral units. Finally for $e<-3$ the unique lowest-valuation terms give $v_3(T_3)=9+3e$, $v_3(N_3)=12+4e$. The Newton polygon has root valuations $3(e+3)$ and $e+3$, both negative.
An integral $j$ gives potentially good reduction, and the only supersingular invariant in characteristic three is $0$. Negative valuation gives potentially multiplicative reduction. In the latter case the modular point is cuspidal after reduction. To make explicit why this causes no denominator problem in Jao's argument [\ref{bib:Jao}, Theorem~4.3], his level-three quotient coordinate is $h=27(m-2)$, as computed below in Section~\ref{sec:split-cm-edges}. If $e<-3$ then $v_3(h)=e+3<0$. Write $h=x/y$ in lowest terms with $y>0$. For the monic integral polynomial $P$ of even degree $n$ used in that proof one has
\[
 y^nP(x/y)\equiv x^n\not\equiv0\pmod3 .
\]
Thus the numerator is a unit square modulo $3$ and the denominator is a square. If $e=-3$, $h$ is a unit at $3$ and the ordinary reductions are disjoint from the supersingular ones. Indeed, let $T$ denote the coordinate of Jao's formula~(4), so that $h=T+729/T$ by his formulas~(5)--(6). For a CM endpoint in his construction with supersingular reduction, the monic relation $(T+27)(T+243)^3-jT^3=0$ first makes $T$ integral at a place above $3$, then gives $T^4\equiv0$ there since $j\equiv0$. The same holds for $729/T$ by the other endpoint, so every root of Jao's polynomial reduces to $0$. This proves the stated local exclusion in both cases.
\end{proof}

\begin{theorem}\label{th:parameter-density}
Order the fractions $m=A/B$ with $0<A<4B$, $B>0$, $\gcd(A,B)=1$ by $H(m)=\max(A,B)$. In signature four the proportion of such bases with infinitely many supersingular primes and no finite detector tends to one. In signature three the denominator criterion $27\mid B$ alone accounts for a proportion $1/36$.
\end{theorem}
\begin{proof}
The scaled pairs lie in the fixed polygon $0<x,y\le1$, $x<4y$, of positive area. For any fixed modulus $M$ each residue pair contains $\operatorname{area}\cdot H^2/M^2+O_M(H)$ points by counting intersecting unit boxes along the boundary. The primitive points have density $1/\zeta(2)$ in the polygon. To see this first impose primitiveness only at primes up to $L$, using the Chinese remainder theorem. The number of pairs with both coordinates divisible by a prime exceeding $L$ is at most $\sum_{d>L}^{H}\lfloor H/d\rfloor^2=O(H^2/L)$. This proves the density and the same argument gives independent local distributions at any fixed list of primes, conditioned at each prime on the pair not being $(0,0)$ modulo that prime.

For signature four and a given prime $q\equiv1\pmod4$ it suffices that $v_q(A)=1$ and $q\nmid B$. Before conditioning this has probability $(q-1)^2/q^3$. Conditional on primitiveness at $q$ it has probability $c_q=(q-1)/(q(q+1))$. For a finite set $F$ of such primes the proportion escaping their tests thus tends to $\prod_{q\in F}(1-c_q)$. The sum of the reciprocals of primes $1\bmod4$ diverges, by Dirichlet's theorem in its reciprocal-prime form, and $c_q=1/q+O(q^{-2})$. The product can therefore be made arbitrarily small. Theorem~\ref{th:sheets} applies for every witness, and discarding finitely many CM values does not affect density. For signature three the conditional probability of $27\mid B$ is $[(1/27)(1-1/3)]/(1-1/9)=1/36$. The preceding lemma completes the proof.
\end{proof}
These are densities in the space of parameters. For each fixed non-CM parameter covered above the set of rational primes for which the binomial congruence holds still has density zero by Theorem~\ref{th:sheets}. The explicit norm and denominator tests by themselves do not cover every case. For instance $m=1$ is non-CM in both signatures. It satisfies neither the quartic norm test nor the cubic denominator test. In the quartic parametrization it would require $u^2=3$ or $u^2=-1$, and in the cubic parametrization it would require a rational square equal to $432$.

\begin{lemma}\label{lem:no-real-isogenous}
On either imaginary non-CM sheet the geometric isogeny class contains no curve whose $j$-invariant has a real conjugate. If it contains a curve belonging to a rational unordered isogeny pair of prime degree $q$, then $q=3$ in the cubic signature and $q=2$ in the quartic signature.
\end{lemma}
\begin{proof}
Let $c$ be complex conjugation for the chosen embedding. Put $d=3$ or $2$ respectively. Lemma~\ref{lem:qcurve} supplies an isogeny from $E$ to its conjugate $E^c$ of degree $d$. Since $E$ is non-CM, any two nonzero homomorphisms from $E$ to $E^c$ differ by a rational scalar in the rational Hom space. Their degree ratio is a rational square. If $E\to F$ has degree $n$ and $F\to F^c$ has degree $b$, composition with the dual of the conjugate first isogeny gives a map $E\to E^c$ of degree $n^2b$. Consequently $b/d\in\Q^{\times2}$. An elliptic curve with real invariant permits $b=1$, which is impossible. All conjugates of $E$ are isogenous to $E$, so the same argument excludes a real conjugate of $j(F)$. Complex conjugation in a rational unordered isogeny pair therefore interchanges the two endpoints and permits $b=q$. Since $q,d$ are primes, their ratio is a rational square only for $q=d$.
\end{proof}

\begin{corollary}\label{cor:unit-base-obstruction}
At $m=1$ neither signature can satisfy Elkies' norm test through any isogenous curve with invariant in $k=\Q(\sqrt{-3})$. Neither real descent nor another prime level in Jao's theorem supplies infinitude in these two cases.
\end{corollary}
\begin{proof}
First, $N(j_4-1728)=4096m(8m-81)^2$, while direct expansion of $N_3-1728T_3+1728^2$ gives $729(27m^2-576m-64)^2$. Both norms are squares at $m=1$.

For an elliptic curve in characteristic zero the square class of the discriminant of a monic cubic Weierstrass model records the sign of the Galois permutation on the three nonzero points of order two, by the Vandermonde product of the roots. Its Weierstrass discriminant is $16$ times this cubic discriminant. Thus an odd-degree isogeny over $k$, which identifies the two Galois modules of order-two points, preserves the class of $j-1728=c_6^2/\Delta$ in $k^\times/k^{\times2}$. A quadratic twist preserves $j$.

Let $F$ be geometrically isogenous to $E$ with $j(F)\in k$ and take a model over $k$. Choose a cyclic isogeny $E\to F$ over the algebraic closure: any isogeny kernel of type $(a,ab)$ contains $E[a]$ and dividing this out yields a cyclic kernel. Galois conjugation over $k$ preserves its degree, hence changes the isogeny only by sign in the rank-one Hom space. The kernel is defined over $k$. Its unique subgroup of order equal to the two-part of its order is defined over $k$ as well. One may first quotient by this subgroup and then by the odd-order part; the final quotient has invariant $j(F)$.

In signature three there is no order-two point over $k$. Indeed reduce the monic cubic modulo the prime above $13$ where $t\equiv6$. It becomes $x^3+5x+11$, whose values at $0,1,\ldots,12$ are
\[
 11,4,3,1,4,5,10,12,4,5,8,6,5\pmod {13}.
\]
A $k$-rational root would be integral at this prime by monicity and would give a root of this reduction. Thus the cyclic isogeny has odd degree. In signature four the only order-two subgroup over $k$ is the distinguished one, since the additional root criterion in Theorem~\ref{th:neighbor-tests} would require $u^2=3$ or $-1$. Its quotient is a twist of the conjugate curve, which has the same property. Its unique rational subgroup of order two must therefore be the kernel of the dual isogeny. A cyclic subgroup of order four would induce a second step different from this dual: the preimage of the dual kernel is the whole $E[2]$, which is not cyclic. Hence the two-part of a cyclic kernel is at most two. After that step its starting invariant for the odd quotient is either $j(E)$ or its conjugate. In either case the rational norm is still a square. This proves the assertion about the norm for every such $F$.

Apply Lemma~\ref{lem:no-real-isogenous} to rule out real descent in both cases and Jao's list of odd levels in the quartic case. In the cubic case $v_3(m)=0$, so Lemma~\ref{lem:jao-den} gives potentially supersingular reduction above $3$. Potentially supersingular reduction is invariant under isogeny, since after finite extension both curves have good reduction and reducing the isogeny preserves the Newton polygon. This also excludes Jao's level-three hypothesis throughout the isogeny class. Section~\ref{sec:split-cm-edges} proves infinitude for both unit-base curves by using horizontal CM isogenies at split level.
\end{proof}

\section{Infinitude on the rational imaginary sheets}
\label{sec:split-cm-edges}

Let $d=2$ in signature four and $d=3$ in signature three. The level
$d$ is the degree of the marked isogeny, and is distinct from the
rational prime of reduction. We use discriminants for which the
level splits. This lets the sign argument take place at a single
auxiliary prime.

Write $w_d$ for the Fricke involution on $X_0(d)$ and put $A=d^{6/(d-1)}$.
In this section $A$ is $64$ or $27$. Use the modular coordinates
\[
 T(\tau)=\big(\eta(\tau)/\eta(d\tau)\big)^{24/(d-1)},\qquad
 H=T+A^2/T .
\]
Here $\eta(\tau)=e^{2\pi i\tau/24}\prod_{j\ge1}(1-e^{2\pi i j\tau})$
for $\operatorname{Im}\tau>0$. The eta transformation under
$\tau\mapsto-1/\tau$ gives, using the same square-root branch in both factors,
\[
 T(-1/(d\tau))
 =\left(\frac{\sqrt{-id\tau}\,\eta(d\tau)}
                   {\sqrt{-i\tau}\,\eta(\tau)}\right)^{24/(d-1)}
 =d^{12/(d-1)}/T(\tau)=A^2/T(\tau).
\] The standard genus-zero
coordinates and their forgetful maps (see Maier [\ref{bib:MaierEdge}],
Tables 2 and 4, after the Fricke change of coordinate) are
\[
 J_2(T)=(T+256)^3/T^2,\qquad
 J_3(T)=(T+27)(T+243)^3/T^3 .
\]
Here the subscripts on $J_d(T)$ denote the modular level; they do
not denote the elliptic signature. The other endpoint has invariant
$J_d(A^2/T)$. The coordinate $T$ identifies $X_0(d)$ with the projective
line over $\Q$, and $H$ identifies its Fricke quotient with the projective
line. Below we specialize the displayed rational functions only at
units away from $6$. This uses the identities on characteristic-zero
points and does not require that two marked subgroups be distinguished
by a coarse coordinate after reduction. To realize the two endpoint invariants of Lemma~\ref{lem:qcurve}
on this modular curve, take
\[
 T=64(1-t)/(1+t)\quad(d=2),\qquad
 T=27(1+t)/(1-t)\quad(d=3),\qquad h=H=A(m-2).
\]
Indeed set $U=(1-t)/(1+t)$. Then
\[
 U+U^{-1}=\frac{2(1+t^2)}{1-t^2}=m-2.
\]
At level two $J_2(64U)=64(5+3t)^3/((1-t)^2(1+t))$. At level
three $J_3(27/U)=432(5-4t)^3/((1-t)(1+t)^3)$. These are precisely
the invariants in the proof of Theorem~\ref{th:list}, and interchanging
$t,-t$ interchanges the endpoints. For a non-CM pair, the Hom space has
rational dimension one, so two isogenies of the same degree between
these endpoints differ only by sign after choosing identifications.
Thus in the non-CM case this coordinate gives the marked isogeny
itself up to isomorphism. In the CM case only the two endpoint
invariants are needed and no uniqueness of isogenies is asserted. For $0<m<4$,
its rational quotient coordinate lies in $(-2A,2A)$.

\begin{lemma}[The polynomial of horizontal edges]\label{lem:horizontal-edge-polynomial}
Take a prime $\ell>4d$ with $\ell\equiv-1\pmod {24}$, put
$K=\Q(\sqrt{-\ell})$, and let $\mathcal O$ be its ring of integers.
There exists a monic polynomial $C_{d,\ell}(X)\in\Z[X]$ whose simple
roots are the Fricke coordinates of all unordered horizontal
$d$-isogenies between curves with endomorphism ring $\mathcal O$.
It has odd degree, exactly one real root, and its reduction has the form
\[
 C_{d,\ell}(X)=(X-2A)R(X)^2\quad\text{in }\F_\ell[X].
\]
Here a horizontal isogeny preserves the full endomorphism ring.
\end{lemma}
\begin{proof}
The discriminant of $K$ is $-\ell$. Genus theory gives odd class number
$h_K$: there is only one prime discriminant, so the class group modulo
squares is trivial. Both $2$ and $3$ split by $-\ell\equiv1\bmod24$.
Choose one prime $\mathfrak d$ above $d$. The complex multiplication
description by ideal lattices identifies each oriented edge with
$\mathbb C/I\to\mathbb C/(\mathfrak d^{-1}I)$, or with the other
choice $\overline{\mathfrak d}$. Taking the dual reverses the choice.
The only $\mathcal O$-stable lines of order $d$ are these two, by
$\mathcal O/d\mathcal O=\F_d\times\F_d$ acting on the free rank-one
module $I/dI$. An isogeny to another maximal-order lattice has
$\mathcal O$-stable kernel because both lattices have this multiplier
ring. Indeed, after scaling the target lattice, the map is the inclusion
$I\subset I'$ and $\mathcal O I'\subset I'$, so that $I'/I$ is stable.
The class of $\mathfrak d$ is nontrivial.
Indeed, when $\ell>4d$ a
nonrational integer of $K$ has norm at least $\ell/4$ and a rational
integer has square norm. No element has norm $d$, so $\mathfrak d$ is nonprincipal. As $h_K$ is odd, its class has order greater than two. Put $D_0=[\mathfrak d]$ and index the forward edges by ideal classes
$a$, with endpoints $a$ and $D_0^{-1}a$. A loop would give $D_0=1$.
If two different forward labels gave the same unordered pair,
the second would have to be $D_0^{-1}a$, with $D_0^{-2}a=a$,
contrary to the order of $D_0$. Thus there are $h_K$ such pairs.

Let $L$ be the Hilbert class field of $K$. The main theorem of complex
multiplication, the ideal action, and genus theory are used in their
classical form [\ref{bib:CoxEdge}, Chapters 2--3]. The invariants of the
endpoints lie in $L$. Over $L$ one may choose a model with all of
$\mathcal O$ acting: for any model there, Galois over $L$ fixes the
action on its one-dimensional tangent space, which in characteristic
zero distinguishes the endomorphisms. The $\mathfrak d$-subgroup is
therefore defined over $L$. The group $\mathrm{Cl}(\mathcal O)$
translates the ideal labels simply transitively. Complex conjugation
inverts the labels and interchanges the two primes over $d$.
On the unordered pair labelled by $a$, complex conjugation sends
$\{a,D_0^{-1}a\}$ to $\{a^{-1},D_0a^{-1}\}$. The new forward label
is $D_0a^{-1}$. The action on unordered edges is therefore
$a\mapsto Da^{-1}$ for any element of $\Gal(L/\Q)$ not fixing $K$,
where $D$ is fixed by the choice of element. We call such an element
a reflection. As the class group is abelian of odd order, the squaring
map is bijective, and $a^2=D$ has exactly one solution. This proves the assertion about real
roots, since the coordinates distinguish unordered edges. More explicitly, the two preimages of any finite $H$
are the roots of $T^2-HT+A^2$ and are exchanged by the Fricke
involution. Repetition would give a self-isogeny in the present
orbit, already ruled out by $D_0\ne1$. Hence distinct labels
give distinct $H$ even as algebraic numbers. The full
orbit is Galois invariant. Both $T$ and its reverse $A^2/T$ are
algebraic integers: clearing denominators in each displayed formula
for $J_d$ gives a monic polynomial in $T$ over $\Z[J_d]$, and CM
invariants are integral. Their sums are integral, proving that the
monic orbit polynomial has coefficients in $\Z$.

Fix a prime of $L$ over $\ell$. Since $L/K$ is unramified and
$K/\Q$ is ramified there, the inertia group has order two and is a
reflection. Its paired roots have equal reductions. Let $x$ be an
orientation of the unique unordered edge it fixes. In characteristic
zero inertia sends $x$ to $w_d x$, because it interchanges the two
split ideals. Since $T$ and $A^2/T$ are integral and their product is an
$\ell$-adic unit, both are units. Inertia acts trivially on their
residues. Hence $\widetilde T=A^2/\widetilde T$ and the only possibilities
are $\widetilde T=A$ or $-A$. We now distinguish these two signs.

\emph{Specialization of the CM actions.}
Choose an inertia lift $\sigma$ to the absolute Galois group at the
chosen place. Write $\phi:E\to E'$ for the oriented isogeny.
There is an isomorphism $b:E'\to E^\sigma$ because the orientations
are reversed. The natural CM actions $\iota_E,\iota_{E'}$ have
the same characteristic-zero type under the isogeny. For all
$v\in\mathcal O$ one has
\[
 b\iota_{E'}(v)b^{-1}=\big(\iota_E(\bar v)\big)^\sigma.
\]
Indeed the tangent actions on both sides are the same: isomorphisms
between one-dimensional tangent spaces preserve scalars and $\sigma$
conjugates $K$. Faithfulness of the characteristic-zero tangent
action proves the equality. Both curves have potentially good reduction because their
$j$-invariants are integral. Pass to a finite Galois extension of
the local field containing the coefficients of the curves, the
isogeny, the isomorphism and a generator of each CM action, in which
both curves have good models. Morphisms extend uniquely to the
abelian schemes by the N\'eron mapping property. To check the degree, fix a prime $r\ne\ell$.
Reduction identifies the $r$-power torsion of the two good models
with that of their special fibres, compatibly with the Weil pairings.
For symplectic bases relative to the same compatible roots of unity,
the determinant of the matrix of $\phi$ on the Tate modules is $d$:
the equality $e_{r^n}(\phi P,\phi Q)=e_{r^n}(P,Q)^d$ gives this
modulo $r^n$ for all $n$. The specialized matrix is identical, so
the specialized map still has degree $d$.
The reduced map $\widetilde b$ is still an isomorphism, as its inverse
also extends. The good model of $E$ and its $\sigma$-conjugate have
identical residue equations because $\sigma$ belongs to inertia.
In particular the reduction of the conjugate of a morphism,
in these conjugate models, has the same coefficients as its own
reduction. This is the point at which inertia, as opposed to an
arbitrary element of the decomposition group, is essential.
Using that identification and reducing $b\phi$ gives an endomorphism
$u$ of $\widetilde E$, of degree $d$, satisfying
\[
 u\iota(v)=\iota(\bar v)u .
\]
Here $\iota$ is the reduced embedding. It is injective because the
kernel is an ideal of $\mathcal O$ and cannot contain any nonzero
integer, as multiplication by $n\ne0$ has degree $n^2$ even in
positive characteristic. Every nonzero ideal would contain $z\bar z$
for some $z\ne0$ in that ideal. The curve is
supersingular by the ramified case of Deuring's reduction theorem
[\ref{bib:LangEdge}, Chapter~13, Theorem~12].
In its quaternion endomorphism algebra, put
$z_0=\iota(\sqrt{-\ell})$. Then $z_0uz_0^{-1}=-u$ shows that
$u$ has reduced trace zero by invariance under conjugation. Its
reduced norm is its degree $d$. Hence $u^2=-d$.

\emph{Distinguishing the two branches.}
Suppose $\widetilde T=-A$. The corresponding source invariants are
\[
 J_2(-64)=1728,\qquad J_3(-27)=0.
\]
On the reduced curve there is an
endomorphism $v$ with the following relation and degree $b$:
\[
 \begin{array}{c|c|c|c}
 d&\text{relation}& b &\Q(v)\\ \hline
 2&v^2+1=0&1&\Q(i)\\
 3&v^2-v+1=0&1&\Q(\sqrt{-3})\\
 \end{array}
\]
For $d=2$ choose $i^2=-1$ and use $(x,y)\mapsto(-x,iy)$ on $y^2=x^3-x$.
For $d=3$ take the negative of $(x,y)\mapsto(\zeta_3 x,y)$
on $y^2=x^3+1$, where $\zeta_3$ is a primitive cube root.
The automorphism before taking the negative has order three,
so cancelling its difference from $1$ in the endomorphism
algebra yields the asserted relation.

Write $w=uv-vu$. Its differential is zero, because differentials
at the identity are scalars on one tangent line. If $w\ne0$,
it is an inseparable isogeny, so $\ell\mid\deg w$. On the other
hand, the degree is the positive definite reduced norm, and
its parallelogram identity gives
\[
 \deg(w)+\deg(uv+vu)=2\deg(uv)+2\deg(vu)=4db.
\]
In both cases $\ell>4db=4d$.
Therefore $w=0$.

The centralizer of $v$ in the rational quaternion algebra
is $\Q(v)$. Indeed after extending scalars to $\mathbb C$,
the algebra becomes $M_2(\mathbb C)$, and $v$ has two distinct
eigenvalues by its irreducible quadratic. Its centralizer is the
two-dimensional space of diagonal matrices in an eigenbasis.
The rational centralizer has this same dimension by invariance
of the rank of a rational matrix under scalar extension. Thus the
two-dimensional subfield $\Q(v)$ exhausts it.

For $d=2$ this forces $u\in\Q(i)$. Trace zero makes $u$ a
rational multiple of $i$, impossible since $u^2=-2$.
For $d=3$ we have $(2v-1)^2=-d=u^2$ in the quadratic
field $\Q(v)$, hence $u=\pm(2v-1)$. Both possibilities act as
the identity on $\widetilde E[2]$. However,
$\omega_0=(1+\sqrt{-\ell})/2$ satisfies
$\omega_0+\bar\omega_0=1$. Restrict
$u\iota(\omega_0)=\iota(\bar\omega_0)u$ to this group.
It would give $2\iota(\omega_0)=1$ there, impossible because
multiplication by $2$ is zero on the nontrivial group
$\widetilde E[2]$. This excludes the negative branch in every case.
The unique inertia-fixed
label reduces to $T=A$ and hence $H=2A$.
All other labels pair modulo $\ell$; Frobenius invariance makes the monic
square root of their product defined over $\F_\ell$ (uniqueness in
odd characteristic). This gives the displayed factorization.
\end{proof}

\begin{lemma}[Placing the real root]\label{lem:placing-edge-root}
Fix $d\in\{2,3\}$, a rational number $-2A<h<2A$, and a positive integer
$M$ divisible by $24$. There are arbitrarily large rational primes
$\ell\equiv-1\pmod M$ for which the real root of $C_{d,\ell}$ is less
than $h$.
\end{lemma}
\begin{proof}
Work in $F=\Q(\sqrt d)$ with embeddings ordered by
$\sqrt d\mapsto\sqrt d,-\sqrt d$. Its ring of integers is
$\Z[\sqrt d]$. Consider $\alpha=B+2C\sqrt d$, where $B,C$ are
positive, $B/C$ is close to $d$ and $B<2C\sqrt d$.
The corresponding quadratic point
\[
 \tau=-\frac{B}{2dC}+i\frac{\sqrt{4dC^2-B^2}}{2dC}
\]
is on the circle $|\tau|=1/\sqrt d$. There
$w_d\tau=-1/(d\tau)=-\bar\tau$. Since $T$ has real Fourier
coefficients, this gives $A^2/T(\tau)=\overline{T(\tau)}$.
In particular $H(\tau)$ is real. At $B/C=d$, the real part of $\tau$
is $-1/2$ and $q=e^{2\pi i\tau}$ belongs to $(-1,0)$. In the
product for $T$ all factors other than $q^{-1}$ are positive real
numbers. Thus $T(\tau)=-A$ and $H(\tau)=-2A$. By continuity there
is an open interval of ratios about $d$ giving $H(\tau)<h$.

To prescribe the congruence and this interval, use Mitsui's prime
number theorem for elements in an arithmetic progression inside a
dilating convex body [\ref{bib:MitsuiEdge}, p.~35; \ref{bib:KaiEdge}, Theorem~1.2.1 with fixed modulus]. Choose a small open
rectangle in $F\otimes\mathbb R=\mathbb R^2$ contained in the cone
where the two embeddings have opposite signs, $B,C>0$, and $B/C$
belongs to the preceding interval. Its closure is disjoint from the
coordinate axes. Shrink the rectangle $\mathcal B$ by a positive homothety so it
lies inside $(-1,1)^2$ and write $\mathfrak m=M\mathcal O_F$.
In the given coordinates $(x_1,x_2)$, the inverse linear
map is $B=(x_1+x_2)/2$ and $C=(x_1-x_2)/(4\sqrt d)$.
The cone is nonempty since $0<d<2\sqrt d$ for $d=2,3$, and that map
is invertible, so a rectangle of positive area with the stated properties
exists. The residue $1$ is invertible modulo $\mathfrak m$, whose norm
$M^2$ is fixed and in particular less than $(\log X)^2$ for all
sufficiently large $X$. The theorem applied to $X\mathcal B$ gives
\[
 \sum_{\substack{\pi\in X\mathcal B\ \mathrm{prime}\\
                  \pi\equiv1\bmod\mathfrak m}}
     \log |N_{F/\Q}(\pi)|
 =c(F,\mathfrak m)\operatorname{area}(\mathcal B)X^2+o(X^2),
 \qquad c(F,\mathfrak m)>0 .
\]
Each summand is at most $2\log X$. Consequently the number of prime
elements is $\gg_{M,\mathcal B} X^2/\log X$.
For a prime element $\pi\equiv1\bmod M\mathcal O_F$,
write $\pi=1+Mu+Mv\sqrt d$. Taking $B=1+Mu$, $C=Mv/2$
gives integers $B,C>0$ since $M$ is even and the point is in
the chosen cone. Its signed norm $B^2-4dC^2$ is negative and
is $1\bmod M$.
Its absolute norm is therefore $3\bmod4$. The absolute norm of a prime
ideal in a quadratic number field is either a rational prime or its
square, and a square cannot be $3\bmod4$. Thus the norm is $-\ell$
for a rational prime $\ell\equiv-1\bmod M$. Both embeddings in the
dilated rectangle have absolute value bounded below by a positive
multiple of $X$, so $\ell$ tends to infinity. 

For every such choice the form $[dC,B,C]$ has discriminant
$B^2-4dC^2=-\ell$ and is primitive (a common divisor would have
its square divide $\ell$). Its lattice $\Z+\Z\tau$ has multiplier
ring equal to the full integer ring $\mathcal O$ of
$\Q(\sqrt{-\ell})$. Indeed $\omega=dC\tau=(-B+\sqrt{-\ell})/2$
generates $\mathcal O$ since $B$ is odd, and
$\omega\cdot 1=dC\tau$, $\omega\tau=-B\tau-C$ both belong to the
lattice. Conversely a multiplier is integral by its action on this
rank-two lattice. The point on $X_0(d)$ represented by $\tau$ is
marked by the subgroup generated by $1/d$. Multiplication by $\omega$
sends $1/d$ to $C\tau$, zero modulo the lattice. Thus the enlarged
lattice $\frac1d\Z+\Z\tau$ is also stable under $\mathcal O$ and
its multiplier ring is again $\mathcal O$.
Consequently $H(\tau)$ is a root of $C_{d,\ell}$. It is the unique
real root by Lemma~\ref{lem:horizontal-edge-polynomial}. Its construction
gives the claimed strict inequality. We discard the finitely many
$\ell\le4d$ at the outset so that Lemma~\ref{lem:horizontal-edge-polynomial}
always applies.
\end{proof}

\begin{theorem}[Infinitude on two Fricke quotients]
\label{th:all-rational-imaginary-edges}
Every noncuspidal rational point of $X_0^+(d)$, $d=2,3$,
has infinitely many supersingular primes. Their natural density
among rational primes is $1/2$ for CM points and zero otherwise.
\end{theorem}
\begin{proof}
Let $h$ be the finite rational coordinate $H$ of the point.
The two possible lifts have coordinates satisfying $T^2-hT+A^2=0$.
If $h^2\ge4A^2$, these lie in a field with a real embedding.
The invariant $J_d(T)$ has a model over this field, so the theorem
of Elkies \cite{elk} gives infinitely many supersingular primes.
Each rational prime has at most two primes in this field, so
infinitely many distinct rational primes occur. For a CM endpoint
at any $h$, Deuring and Chebotarev also give infinitude and
density $1/2$. If the endpoints are non-CM, choose a curve
over $\Q(T)$ with the given invariant. The nontrivial conjugate,
when present, has invariant $J_d(A^2/T)$ and is therefore
geometrically isogenous to it. The projective argument of
Theorem~\ref{th:sheets} gives density zero for these rational primes.

It remains to prove infinitude for $-2A<h<2A$ in the non-CM case.
Write $h=x/y$ in lowest terms with $y>0$, so $2Ay-x>0$.
Prescribe an arbitrary finite
set $\Sigma$ of rational primes. Enlarge it to contain the primes of
bad reduction of the chosen models, the primes $2,3,d$, and all prime
divisors of $y(2Ay-x)$.
Choose $M$ divisible by $24d$ and by every prime of $\Sigma$.
Take $\ell\notin\Sigma$ as in Lemma~\ref{lem:placing-edge-root} and
large enough for Lemma~\ref{lem:horizontal-edge-polynomial}. For each
$q\in\Sigma$ one has $(q/\ell)=1$, where the parentheses denote the
Legendre symbol. For $q=2$ this follows from $\ell\equiv7\bmod8$.
For odd $q$ quadratic reciprocity and $\ell\equiv-1\bmod q$ give
\[
 (q/\ell)=(\ell/q)(-1)^{(q-1)/2}
          =(-1/q)(-1)^{(q-1)/2}=1 .
\]
Consequently $((x-2Ay)/\ell)=-1$, since every prime factor of
$2Ay-x$ has symbol $+1$ and $(-1/\ell)=-1$.

Let $K=\Q(\sqrt{-\ell})$, let $n=h_K$ be the odd degree of
$C_{d,\ell}$ and set
$Z=y^n C_{d,\ell}(x/y)\in\Z$. This integer is strictly positive:
the polynomial is monic, its only real root is less than $h$, and
each nonreal conjugate pair contributes a positive factor. If
$\ell\mid Z$, use $q=\ell$. Otherwise $y$ is a unit modulo $\ell$,
and Lemma~\ref{lem:horizontal-edge-polynomial} gives
\[
 Z\equiv(x-2Ay)\bigl(y^{(n-1)/2}R(x/y)\bigr)^2\pmod\ell .
\]
The square is nonzero, so $(Z/\ell)=-1$. As $Z$ is a positive
integer, multiplicativity gives a prime divisor $q$ of odd
multiplicity with $(q/\ell)=-1$. Hence $q\notin\Sigma$.
For such an odd $q$, quadratic reciprocity gives
$(-\ell/q)=(q/\ell)=-1$; thus $q$ is inert in $K$. The alternative
$q=\ell$ is ramified and also lies outside $\Sigma$.

In either case $q\nmid y$. Choose a prime over $q$ in a common
number field of definition of the marked pair and all the CM edges.
The integral factorization $Z=\prod_i(x-yH_i)$, where the $H_i$
are the edge coordinates, shows that $h$ and some $H_i$ have equal
residues.
Both endpoint curves therefore have, in the algebraic closure of the
residue field, the invariants at the endpoints of that reduced edge:
the two oriented lifts are given by the roots of $T^2-hT+A^2=0$.
Indeed the two monic quadratics have the same reduction because their
constant terms agree and $h\equiv H_i$ at this prime. The two roots are integral units locally, since their sum is
integral and their product $A^2$ is a unit. The formulas for $J_d$
therefore specialize with unit denominators, even if the two roots
coincide. The CM endpoints have potentially good reduction by
integrality of their invariants. After a finite extension giving good
reduction, both are supersingular by Deuring's theorem at an inert or
ramified prime of their CM field. Supersingularity depends only on the geometric
isomorphism class. We have constructed a supersingular rational prime
outside every prescribed finite set. This proves Theorem~\ref{intro:fricke}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:detect}]
For $s=3,4$ the formulas at the start of this section associate to
$m\ne0$ an unordered pair with $h=A(m-2)$. Its two invariants
are those of the given curves. By Lemma~\ref{lem:hasse},
$\mathcal P_s(m)$ and the supersingular prime set differ by at
most finitely many primes. Theorem~\ref{th:all-rational-imaginary-edges}
gives infinitude irrespective of the sign of $1-4/m$.
The classification of Theorem~\ref{th:list} and the density
and detector assertions of Theorem~\ref{th:sheets} now give all parts
of Theorem~\ref{intro:detect}.
\end{proof}

\begin{corollary}[Splitting at the unit base]\label{cor:unit-inert}
In either signature, if a rational prime $p>3$ satisfies
$S_{-1/s,p}(1)\equiv0\pmod{p^2}$, then $p\equiv2\pmod3$.
In each signature infinitely many primes in this residue class satisfy the
congruence.
\end{corollary}
\begin{proof}
Here $t^2=-3$. Neither list in Theorem~\ref{th:list}
contains $1$, so Theorem~\ref{intro:detect} gives infinitude and density
zero. Since $m=1$, $h=-A$ lies strictly between $-2A$ and $2A$.
In Theorem~\ref{th:all-rational-imaginary-edges} the choice $x=-A$,
$y=1$ gives $2Ay-x=3A$ with no prime divisors outside $\{2,3\}$.
The two equations have good reduction at every prime
above $p>3$. Indeed $1\pm t$ have norm $4$, and in the discriminants
of the displayed equations the only remaining prime factors are $2,3$.
Suppose that $p\equiv1\bmod3$, so $t\in\F_p$. If the curve were
supersingular its Frobenius trace would be divisible by $p$ and of
absolute value at most $2\sqrt p<p$, hence its group of $\F_p$-points
would have order $p+1$.

In signature three, $(3,2(1+t))$ has order three by
Lemma~\ref{lem:qcurve}. This contradicts $p+1\equiv2\bmod3$.

In signature four write $\xi=(1+t)/2$. Then $\xi^2-\xi+1=0$,
so $\xi$ has order six and $\xi^{-1}=(1-t)/2$. The translated
model in Lemma~\ref{lem:qcurve} is
\[
 y^2=x(x^2-6x+b),\qquad b=9\xi^{-1},\qquad 36-4b=36\xi .
\]
The last identity uses $1-\xi^{-1}=\xi$. By cyclicity of
$\F_p^\times$, an element of order six is a square exactly when
$12\mid p-1$. If $p\equiv1\bmod12$, the quadratic factor splits
into two distinct nonzero roots. The group therefore contains all
four points of order dividing two, whereas $p+1\equiv2\bmod4$.
If $p\equiv7\bmod12$, the quadratic factor is irreducible and $b$
is a nonsquare. The point $(0,0)$ is the unique rational point
of order two. In this abelian group the kernel of doubling has order two. Its image
therefore has order $(p+1)/2$, which is even. Pairing each element
of the image with its inverse leaves a nonidentity point of order two.
That point must be $(0,0)$, so some $Q$ satisfies $2Q=(0,0)$ and
has order four. Write $Q=(u,v)$,
so $v\ne0$. The tangent formula for $y^2=x^3-6x^2+bx$ gives
\[
 x(2Q)=\frac{(3u^2-12u+b)^2}{4v^2}+6-2u
       =\frac{(u^2-b)^2}{4v^2}.
\]
For the last equality, the numerator after multiplication by $4v^2$ is
\[
 (3u^2-12u+b)^2+(24-8u)(u^3-6u^2+bu)
 =u^4-2bu^2+b^2.
\]
Since $2Q=(0,0)$ this requires $u^2=b$, impossible. These two
cases exhaust split primes. The conclusion follows from
Lemma~\ref{lem:hasse} and Theorem~\ref{th:all-rational-imaginary-edges}.
This proves Corollary~\ref{intro:unit}.
\end{proof}

\paragraph{An exact example at both levels.}
For discriminant $-23$ the Hilbert polynomial is
$X^3+3491750X^2-5151296875X+12771880859375$. The two edge polynomials
and their specializations are
\[
\begin{aligned}
 C_{2,23}(H)&=H^3+166H^2+3491477H+411133423,\\
 C_{3,23}(H)&=H^3-79H^2+13334H+1092239,\\
 C_{2,23}(-64)&=17\cdot1601\cdot6911,\qquad
 C_{3,23}(-27)=107\cdot6121.
\end{aligned}
\]
To obtain the polynomials, take the monic gcd of the numerators
of the Hilbert polynomial at $J_d(T)$ and at $J_d(A^2/T)$, then
eliminate $T$ using $T^2-HT+A^2=0$. The resultant is, up to
constant, the square of the unordered-edge polynomial, since
each edge has two orientations. Direct factoring mod $23$ gives
$(H-128)(H+9)^2$ at level two and $(H-54)(H-1)^2$ at level three.
The three factors listed at level two and $107$ at level three
are quadratic nonresidues modulo $23$. Thus the construction yields
actual supersingular primes in both signatures. For a direct independent
check at $m=1$, the summands $b_k$ of $S_{-1/s,p}(1)$ satisfy $b_0=1$ and
\[
 b_{k+1}=b_k\frac{2(2k+1)(sk+1)(sk+s-1)}{s^2(k+1)^3}
 \qquad(0\le k<p-1).
\]
This follows by dividing consecutive central and generalized binomial
coefficients. All denominators here are units modulo $p^2$ at the
listed primes. Summing by this recurrence gives residue zero for the
three quartic primes and for the cubic prime $107$. The cubic sum at
$6121$, a square modulo $23$, has residue $19053667\bmod 6121^2$.
The script \texttt{verify\_split\_edges.py} reproduces the resultants,
factorizations, quadratic symbols and residues. At each of the levels
$2,3$ it also checks the degree, the real-root count and the
factorization modulo $\ell$ for
$\ell=23,47,71,167,191,239,263,311$. The class polynomials are
recovered with $220$ decimal digits of interval working precision,
and the subsequent gcds, resultants and real-root counts use exact
arithmetic. As a separate check the GPU computation
in the supplement tested every one of the $17\,982$ primes
$5\le p\le200\,000$ at $m=1$. The GPU computes the sequence
$R_n=n!(-t)^n P_n(t)$ with $t^2=-3$ and $n=\lfloor p/s\rfloor$.
This normalization is a unit multiple of the Legendre value for $n<p$.
Multiplying $(n+1)P_{n+1}=(2n+1)tP_n-nP_{n-1}$ by $n!(-t)^{n+1}$ gives
\[
 R_0=1,\quad R_1=3,\quad R_{n+1}=3(2n+1)R_n+3n^2R_{n-1}.
\]
The $45$ cubic zeros start at $53$, $107$ and $431$. The $25$ quartic
zeros start at $17$, $863$, $1151$ and $1601$. A second calculation used
$R_n=n![x^n](x^2+3x+3)^n$. Indeed the generating function of these
central coefficients is $(1-6z-3z^2)^{-1/2}$, as follows by taking
the constant term of $1/(1-z(x+3+3/x))$ and expanding in $z$. This is
also the Legendre generating function at the argument $t$ and variable
$-tz$. The archived GPU output and the independent CPU computation agree
in all $35\,964$ residues. These finite checks are separate from
the proof of infinitude.

\section*{Code and reproducibility}
The programs and the recorded outputs are deposited at Zenodo,
\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The files of this article are in the directory \texttt{supersingular\_primes/} of that
archive, and the paths below are relative to it.

The accompanying directory contains the exact CM tables, the rational
and interval checks of the class polynomials and the independent
coefficient tests of the Hasse invariants. The files
\texttt{verify\_cm\_tables.py}, \texttt{verify\_cm\_reductions.py}
and \texttt{verify\_split\_edges.py} specify the finite computations.
For the unit base the CUDA code evaluates the Legendre recurrence,
and the independent C++ code evaluates a multinomial formula. The
finite samples illustrate the reduction criterion. The infinitude
argument constructs a prime outside an arbitrary prescribed finite set.
An extended calculation in \texttt{supplemental\_gpu/} covers all
$33\,858$ primes from $5$ through $400\,000$. It yields $62$ cubic and
$37$ quartic zeros. All $67\,716$ residues agree with the independent
CPU calculation. The CSV digest is recorded in \texttt{m1\_receipt.json}.
The two ranges overlap and their counts are not additive.

The directory \texttt{independent/} contains two programs written for
the revision of December 2026 without reference to those above. The
script \texttt{check\_supersingular.py} constructs the polynomials
$C_{d,\ell}$ of Lemma~\ref{lem:horizontal-edge-polynomial} numerically
for $d=2,3$ and the thirteen primes $\ell\equiv-1\pmod{24}$ up to
$503$. It confirms their degree, integrality, single real root and
reduction modulo $\ell$, and recovers the two polynomials at $\ell=23$
displayed above. For the parameters of Theorem~\ref{th:list} it
compares the vanishing of the sums modulo $p^2$ with inertness in the
CM field at every prime $5\le p<260$ of good reduction, in $619$ and
$713$ pairs. For ten rational values of $m$ it factors the numerators
of $C_{d,\ell}(A(m-2))$: each of the $358$ prime factors $q$ that are
inert or ramified in $\Q(\sqrt{-\ell})$ gives a sum divisible by
$q^2$, and none of the $128$ split factors does. The program
\texttt{va\_m1\_count.c} repeats the count at $m=1$ for the
$33\,858$ primes from $5$ through $400\,000$ and finds the same $62$
cubic and $37$ quartic zeros.

\section*{Provenance}
OpenAI's ChatGPT and Codex assisted in drafting and revising the
arguments, writing verification code and checking the numerical examples. Claude assisted with
an independent verification pass in December 2026 and with the programs
in \texttt{independent/}.
These computations test finite ranges. No claim of independent human
verification or formal proof certification is made here.

\end{document}